\pdftrailerid{}
\documentclass[12pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,textwidth=5.38in,textheight=7.8in,centering,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{25,52,87}
\definecolor{sea}{RGB}{0,97,95}
\usepackage[unicode,colorlinks=true,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The sharp constant for worst Cayley diameter},pdfauthor={David Ganz}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\F}{\mathbb F_p}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\Delta}

\newcommand{\calA}{\mathcal A}

\newcommand{\calG}{\mathcal G}

\newcommand{\calR}{\mathcal R}

\newcommand{\inv}{\operatorname{inv}}
\newcommand{\one}{\mathbf 1}
\numberwithin{equation}{section}
\title{\bfseries\color{ink}The sharp constant for\\worst Cayley diameter}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How small can the largest diameter of a Cayley graph of a finite group be? We prove that the sharp lower asymptotic constant on the scale $\log |G|/\log\log |G|$ is one, answering a question of Bayasgalan. For each fixed prime $p$ the minimum over groups of order $p^N$ is
\[
 \frac{N}{\log_p N-\log_p\log_p N+O_p(1)}.
\]
The same estimate holds for directed diameter. One group of nilpotency class two works for both bounds at every sufficiently large $N$.

We also determine the leading asymptotic at prescribed dimensions of the elementary abelian quotient and commutator subgroup in a class of central extensions. Interleaving permutations gives many inversion patterns while fixing the letter counts. A triangular construction with Gray codes handles larger commutator subgroups. A random alternating map sends these patterns to central elements. Short additional words cover the missing values simultaneously for all choices of generators.
\end{abstract}
\tableofcontents

\section{Introduction}

Fix a finite group $G$. If $X$ generates $G$, let $\ell_X(g)$ be the least number of letters in a word in $X\cup X^{-1}$ representing $g$. Define
\[
 \dd(G,X)=\max_{g\in G}\ell_X(g),\qquad
 \dd(G)=\max_{\langle X\rangle=G}\dd(G,X).
\]
Write $\ell_X^+$, $\dd^+(G,X)$ and $\dd^+(G)$ when only letters in $X$ are allowed. These lengths are finite since $x^{-1}$ is a nonnegative power of $x$ in a finite group. These are the undirected and directed conventions respectively. We maximize over all generating sets in both conventions. The empty word represents the identity.

For a bounded number of generators, counting words already requires a logarithmic diameter. Ab\'ert and Babai \cite{AB} constructed an infinite family of two-generator groups attaining that order simultaneously for every generating set. The construction answered a question of Lubotzky. Allowing the number of generators to increase gives a different scale.

In a recent paper Bayasgalan \cite[Theorem 1.1]{Bay} showed that the universal lower bound of order $\log |G|/\log\log |G|$ can be attained up to a constant factor. The examples there are free Frattini-class-two groups. Their commutators account for most of the order. Bayasgalan uses complete bipartite pieces of a graph to write prescribed products of commutators efficiently. The last question of \cite[\S4]{Bay} asks for the optimal constant.

We give the constant, including the restriction to any fixed prime, and locate the next term. Unless a base is shown, $\log$ denotes the natural logarithm. The notation $O_p$ allows a constant depending on the fixed prime $p$.

\begin{thm}[Order and diameter]\label{main}
For each fixed prime $p$, let
\[
 M_p(N)=\min_{|G|=p^N}\dd(G),\qquad
 M_p^+(N)=\min_{|G|=p^N}\dd^+(G).
\]
As $N\to\infty$ both minima satisfy
\begin{equation}\label{order}
 \begin{aligned}
 \frac{N}{M_p(N)}&=\log_p N-\log_p\log_p N+O_p(1),\\
 \frac{N}{M_p^+(N)}&=\log_p N-\log_p\log_p N+O_p(1).
 \end{aligned}
\end{equation}
One can use the same group for the two upper bounds on diameter. It has nilpotency class two and exponent $p$ for odd $p$, or exponent four for $p=2$. In particular
\begin{equation}\label{liminf}
 \liminf_{|G|\to\infty}\frac{\dd(G)\log\log |G|}{\log |G|}
 =
 \liminf_{|G|\to\infty}\frac{\dd^+(G)\log\log |G|}{\log |G|}
 =1 .
\end{equation}
\end{thm}

The lower bound follows from the irredundancy argument of \cite[Lemma 4.3]{Bay}, retaining one further term. The main work is to attain it. For comparison, a group of order $p^{d+\binom d2}$ with a generating set of size $d$ already incurs a factor tending to two on the scale of \eqref{liminf}, by counting words in this set. Thus even a sharp analysis of the free examples at their own generator count leaves a gap in the question over all finite groups.

\subsection{Two competing lower bounds}

Let $d\ge 2$, $D=\binom d2$ and $0\le m\le D$. Put $V=\F^d$, $W=\F^m$. Consider finite groups with central elementary abelian commutator subgroup $W$ and elementary abelian quotient $V=G/W$. Identifications with the displayed spaces are understood. We allow $m=0$. Denote this class by $\calG_p(d,m)$.

Every such group is generated by lifts of any basis of $V$. Indeed the lifts generate all commutators since changes by central elements preserve commutators. Conversely any generating set contains such lifts. Put
\[
 \lambda=\log_p d,\quad b_-=\lfloor p/2\rfloor,\quad b_+=p-1,
 \qquad L_\sigma(d,m)=\max\{b_\sigma d,m/\lambda\},
\]
where $\sigma=-$ permits inverses and $\sigma=+$ requires positive letters. Write $\dd^-=\dd$. The quotient has diameter $b_\sigma d$ with respect to a basis. Counting all words in its lifts gives a second lower bound of approximately $(d+m)/\lambda$. When this term matters, removing $d/\lambda$ makes only a small relative difference.

\begin{thm}[Prescribed dimensions]\label{profile}
For each fixed $p$, uniformly for $0\le m\le \binom d2$ as $d\to\infty$,
\begin{equation}\label{profileeq}
 \min_{G\in\calG_p(d,m)}\dd^\sigma(G)
   =(1+o_p(1))L_\sigma(d,m),\qquad \sigma\in\{-,+\}.
\end{equation}
The upper bounds hold for a common group. More precisely, for every fixed $A>0$ and $m\le A d\lambda$ the two minima equal
\begin{equation}\label{fine}
 L_\sigma(d,m)+O_{p,A}(d/\lambda).
\end{equation}
The examples for $m>0$ have exponent $p$ for odd $p$ and exponent four for $p=2$.
\end{thm}

The minimum in \eqref{profileeq} matters. A large direct elementary abelian factor can use up many generators while contributing no commutators. We give examples in Section~\ref{examples} where this increases the leading constant. In the opposite direction the upper bound near $m=D$ will hold for every group in the class.

\subsection{Why prescribe the quotient?}

For a group close to the bound in \eqref{order}, the number of independent quotient directions is roughly $N/\log_p N$. To write an arbitrary quotient element one may already need a word of that order. A subsequent independent construction of a central word of length $N/\log_p N$ could double the answer.

We use the order of the letters that write the quotient to write most of the center at the same time. To illustrate the principle, permute $d$ distinct generators. The image in the quotient stays fixed, and the $\binom d2$ pairwise order comparisons determine the permutation. All $d!$ possibilities are thus distinct as formal inversion vectors, even after reduction modulo two. Their logarithm to base $p$ is
\[
 d\log_p d-O_p(d).
\]
These comparisons are highly dependent. Nevertheless they give nearly the full number of choices that a word of length $d$ could convey. The construction must retain this property for an arbitrary prescribed quotient element, including zero, and after passing to a quotient of the space of formal commutators.

For the first requirement we separate repeated occurrences into rounds. The pairs of colors used together in a round are never used together in another round. A prescribed alternating order of the two colors makes the cross comparisons sufficient to recover the two internal permutations. This gives a large set even when every letter occurs a multiple of $p$ times.

For the second requirement consider a uniform linear map
\[
 B:\bigwedge\nolimits^2 V\longrightarrow W .
\]
A choice of generators can depend on $B$. There are about $p^{d^2}$ ordered bases to handle. A high-probability result for a single basis need not give even one map that works for all bases. We use three estimates with different roles.
\begin{enumerate}
\item A count of independent tuples in one large fiber ensures image density at least $p^{-O(d)}$ for the sets used in the transition range.
\item Short sums of commutators expand each such image to within a fraction $p^{-3d}$ of the whole space. In the range of \eqref{fine}, an exceptional subspace of the dual must be eliminated before applying a Fourier estimate.
\item A small number of pair coordinates, left entirely unexamined for the current basis, allow us to cover every target. Their independence is used before the union over bases.
\end{enumerate}

When $m/(d\lambda)$ tends to infinity, enough length is available to write the quotient separately. A triangular arrangement of Gray walks gives the requisite formal vectors. The same arrangement at full length gives an explicit bound for every alternating map onto $W$. This deterministic argument also yields the leading constant for Bayasgalan's free examples.

\subsection{Related work and distinctions of scale}

Worst diameter enters general bounds for arbitrary finite groups, for example those in terms of composition factors and exponents of normal abelian sections of Eberhard, Maini, Sabatini and Tracey \cite{EMST}. For the role of large abelian sections when the size of the generating set is bounded, see Sabatini \cite{Sab}. Here the structure of the group varies to minimize the worst length.

The direction of the optimization distinguishes this problem from the degree--diameter problem for Cayley graphs, treated for abelian groups by Dougherty and Faber \cite{DF}. There one can choose a particular favorable generating set of the prescribed size. In the present problem a single unfavorable basis of the abelianization would disqualify a candidate group.

A second distinction concerns where randomness occurs. El-Baz and Pagano \cite{EP} study random Cayley graphs of finite nilpotent groups of bounded rank and class. Hermon and Olesker-Taylor \cite{HOT} analyze in particular diameter and concentration of distances for random generators of finite abelian groups. Here the rank tends to infinity and the random object is the group law. The model is related to the linear description of finite $p$-groups in Higman's enumeration \cite{Hig} and to the random class-two constructions of Eberhard and Sabatini \cite[\S3]{ES}. We specify the precise measure on maps below. We make no assertion about the uniform distribution on isomorphism classes.

Directed and undirected diameter admit general comparisons, as in the work of Babai \cite{Bab} and Skresanov \cite{Skr}. A comparison with a multiplicative loss would obscure the constant in \eqref{liminf}. We construct the long portions of the directed words with positive letters from the outset. Inverses in short corrections can be written by a bounded number of positive letters.

\section{Counting, quotients and the second term}\label{lower}

\subsection{Irredundant generating sets}

A generating set $X$ is irredundant if removing any one member gives a set that no longer generates. Such a set exists inside every finite generating set. Its size need not be the least number of generators.

\begin{lem}[Irredundancy and volume]\label{vol}
Let $G$ have order $n>1$, and let $X$ be irredundant of size $r$. If $u=\dd(G,X)$ and $v=\dd^+(G,X)$, then
\[
 r\le u\le v,\qquad n\le(2r+1)^u,\qquad n\le(r+1)^v.
\]
\end{lem}
\begin{proof}
Order $X$ as $x_1,\dots,x_r$. Every word for $x_1\cdots x_r$ must contain $x_i$ or $x_i^{-1}$ for each $i$. Otherwise multiply on the left by the inverse of $x_1\cdots x_{i-1}$ and on the right by the inverse of $x_{i+1}\cdots x_r$ to express $x_i$ using the others. This is the irredundancy argument of \cite[Lemma 4.3]{Bay}. For the counts, pad each word on the right with a symbol representing the identity until the length is exactly $u$ or $v$. The number of padded words is an upper bound for the number of their values.
\end{proof}

\begin{cor}\label{lowerglobal}
With $M=\log n$ and $\sigma\in\{-,+\}$,
\begin{equation}\label{denlb}
 \frac{M}{\dd^\sigma(G)}
 \le \log M-\log\log M+O(1).
\end{equation}
For $n=p^N$, equivalently
\[
 \frac{N}{\dd^\sigma(G)}
 \le \log_p N-\log_p\log_p N+O_p(1).
\]
\end{cor}
\begin{proof}
Put $u=\dd^\sigma(G)$, so $M\le u\log(2u+1)$. If $u>2M/\log M$, then $M/u<\frac12\log M$, which suffices for large $M$. Otherwise
\[
 M/u\le\log(4M/\log M+1)
      \le\log M-\log\log M+\log 5
\]
for large $M$. Substitute $M=N\log p$ and divide by $\log p$ to obtain the second assertion.
\end{proof}

There is some rigidity in this bound. Suppose that along a sequence of groups
\[
 \frac{M}{\dd^\sigma(G)}\ge \log M-\log\log M-C
\]
for some constant $C$. Every irredundant generating set has cardinality $r$ satisfying, for sufficiently large $M$,
\[
 \frac12\left(e^{-C}\frac{M}{\log M}-1\right)
 \le r\le \frac{M}{\log M-\log\log M-C}.
\]
Indeed $\log(2r+1)\ge M/\dd^\sigma(G)$ by Lemma~\ref{vol}, and $r\le\dd^\sigma(G)$. Thus attainment up to a bounded term in the denominator forces the generator count into an interval of constant ratio.

\subsection{The lower bound at fixed dimensions}

In the quotient $\F^d$ a vector $u=(u_i)$ needs $\sum_i a_i$ positive letters, with $a_i\in\{0,\dots,p-1\}$ representing $u_i$. With inverses it needs $\sum_i\min(a_i,p-a_i)$. The lower bounds follow by counting occurrences in each coordinate, and concatenating shortest coordinate words gives equality.

\begin{prop}\label{lbprofile}
Every $G\in\calG_p(d,m)$ satisfies
\begin{equation}\label{countp}
 \dd^\sigma(G)\ge
 \max\left\{b_\sigma d,\frac{d+m}{\log_p(c_\sigma d+1)}\right\},
 \qquad c_-=2,\quad c_+=1 .
\end{equation}
In particular this is at least $(1-O_p(1/\lambda))L_\sigma(d,m)$ uniformly in $m$.
\end{prop}
\begin{proof}
Use lifts of one ordered basis as the generating set. Projection to the quotient takes a word to one of the same length. Apply the quotient calculation and count padded words over that basis. For the last assertion use $\log_p(c_\sigma d+1)\le \lambda+\log_p 3$.
\end{proof}

If $m\le A d\lambda$, the relative error in the proposition is $O_{p,A}(d/\lambda)$ in absolute length. This is the tolerance we shall require of the upper bound. A loss of $O(d\log\lambda)$ in the logarithm of the number of formal inversion vectors would be too large for this purpose.

\section{Central extensions and words}\label{words}

\subsection{The groups used for the upper bounds}

Write $U=\bigwedge^2 V$. We use the exterior power also at $p=2$, so $v\wedge v=0$ in every characteristic. Choose a linear map $B:U\to W$ and a bilinear map $f:V\times V\to W$ such that
\[
 f(v,v')-f(v',v)=B(v\wedge v').
\]
One choice is to prescribe $f$ strictly above the diagonal in one fixed ordered basis and set it equal to zero on and below the diagonal. Define
\begin{equation}\label{group}
 (v,w)(v',w')=(v+v',w+w'+f(v,v')).
\end{equation}
We use $G_B$ for the resulting group, suppressing the choice of $f$.

\begin{lem}\label{groupfacts}
Formula \eqref{group} gives a group of order $p^{d+m}$. Its commutator map, with $[x,y]=xyx^{-1}y^{-1}$, is $B$. Every element has order dividing $p$ for odd $p$ and dividing four for $p=2$. If $B$ is surjective, $G_B\in\calG_p(d,m)$. For $m>0$ in the surjective case the stated exponent bounds are equalities.
\end{lem}
\begin{proof}
Associativity follows from
\[
 f(v,v')+f(v+v',v'')=f(v',v'')+f(v,v'+v'').
\]
The identity is $(0,0)$ and the inverse of $(v,w)$ is $(-v,-w+f(v,v))$. The two products in opposite orders differ by $(0,B(v\wedge v'))$, which is central. As wedges span $U$, the commutator subgroup is precisely $0\times B(U)$. Induction gives
\[
 (v,w)^j=\left(jv,jw+\binom j2 f(v,v)\right)
\]
for positive integers $j$. Apply the formula with $j=p$ if $p$ is odd and $j=4$ if $p=2$. A group of exponent two is abelian, by taking inverses of products. This proves exactness for a nonzero commutator subgroup at $p=2$. The odd case follows from the quotient.
\end{proof}

The map $f$ is chosen once before the generating set is known. After a basis change it may have entries on both sides of the diagonal. The proof will only compare words containing the same letters with the same multiplicities. Consequently neither the new diagonal nor the powers of particular lifts enter the counts.

\subsection{Pair coordinates}

Let $e=(e_1,\ldots,e_d)$ be an ordered basis of $V$, and let $x_i$ lift $e_i$. Write
\[
 u_{ij}=e_i\wedge e_j,\qquad z_{ij}=B(u_{ij})\quad (i<j).
\]
A sign $\eta_i\in\{-1,1\}$, constant for each index, specifies the letter $y_i=x_i^{\eta_i}$. For positive words all signs are $1$. If $w$ is a string in the indices, its value is the corresponding product in the $y_i$. Write $\inv_{ij}(w)$ for the number of times an occurrence of $j$ precedes an occurrence of $i$, for $i<j$. Give $w$ the formal vector
\begin{equation}\label{vector}
 a_e(w)=-\sum_{i<j}\eta_i\eta_j\inv_{ij}(w)u_{ij}\in U.
\end{equation}
The integer coefficients here are reduced modulo $p$.

\begin{lem}[Comparing two orders]\label{compare}
Suppose $w,w_0$ have the same multiplicity of every index. Then
\[
 \operatorname{val}(w)\operatorname{val}(w_0)^{-1}
       =B(a_e(w)-a_e(w_0)),
\]
where a central element is written additively on the right. This holds in every group in $\calG_p(d,m)$ with commutator map $B$.
\end{lem}
\begin{proof}
Swapping consecutive letters changes only their mutual inversion count. The relation $y_j y_i=[y_j,y_i]y_i y_j$ contributes $-\eta_i\eta_j z_{ij}$ for an inversion. The signs follow from biadditivity of commutators modulo the center, which in class two follows by moving each factor past a product one at a time. Sort both strings into the same nondecreasing order, collecting the central factors. This proves the identity.
\end{proof}

For later use define the set of formal differences of a family $\mathcal L$ with common multiplicities, choosing $w_0\in\mathcal L$, by
\[
 \calA_e(\mathcal L)=\{a_e(w)-a_e(w_0):w\in\mathcal L\}.
\]
Changing the reference translates the set. If a fixed string is appended to every word the set is unchanged. More generally, for a concatenation of independently chosen strings of fixed multiplicities in each part, the formal difference is the sum of the separate formal differences. Pairs crossing a boundary contribute a fixed product of multiplicities.

\begin{ex}\label{small}
Take $p=3$ with three positive letters. The word $3121$ has inversion counts $1,2,1$ in the coordinates $12,13,23$. Relative to $1123$ the central displacement is
\[
 -z_{12}+z_{13}-z_{23}.
\]
The words $3121$ and $1123$ may have values depending on the lifts. Their ratio has the displayed value for every lift. Over $\mathbb F_2$ the middle term disappears, illustrating why many repeated occurrences can make a direct count of words misleading.
\end{ex}

\subsection{Cost of a correction}

Call a sum of $h$ terms $a z_{ij}$, with $a\in\F$, a correction of size at most $h$. Coefficients may be zero. For any pair we can write
\[
 a z_{ij}=[x_i^{\bar a},x_j], \qquad 0\le\bar a<p,\quad \bar a\equiv a\pmod p.
\]
In a group in $\calG_p(d,m)$ every element has order dividing $p^2$, since its $p$-th power is in $W$. Thus $x_i^{-\bar a}$ can be written with at most $p^2-1$ positive letters, as can $x_j^{-1}$. The single term costs at most $4p^2$ positive letters. This loose bound will be convenient in either convention.

\begin{prop}[From coverage to diameter]\label{translate}
Suppose that for every ordered basis $e$ and quotient element $v$ there is a family of words of length at most $L$ with common multiplicities and signs giving $v$, such that every element of $W$ is a sum of a member of $B(\calA_e)$ and a correction of size at most $h$. Then
\[
 \dd^\sigma(G)\le L+4p^2 h
\]
in the corresponding convention, provided all signs are positive in the directed case.
\end{prop}
\begin{proof}
Take basis lifts from any generating set, and fix a target $g$. Its quotient specifies the family. The difference between $g$ and the reference value lies in $W$. Use coverage for precisely this difference and append a word for the correction. Lemma~\ref{compare} gives the desired value. No condition on the lifts is needed beyond their projections.
\end{proof}

The target difference may depend on every coefficient of $B$, even those unused in constructing $\calA_e$. For this reason the coverage hypotheses below will concern all elements of $W$ at once.

\section{Interleaving permutations with prescribed counts}\label{interleave}

The aim of this section is a word family for which the map to formal inversion vectors is injective. We want the logarithm of its size to lose only a constant per letter compared with unrestricted choices from a $d$-letter alphabet. The letter counts are bounded but may vary from one letter to another.

\subsection{Alternation recovers two permutations}

Take two disjoint sets $P,Q$ of size $h$ and order them separately. Form a word
\[
 P_1 Q_1 P_2 Q_2\cdots P_h Q_h .
\]
For each named member of $P$ the number of members of $Q$ preceding it determines its position in $P$. For each named member of $Q$ the number of members of $P$ preceding it determines its position in $Q$. Thus the $h^2$ comparisons between members of the two sets determine both permutations.

The use of ordinary integer counts in this observation is legitimate even if the formal vectors have coefficients in $\F$. Each pair contributes just one bit in the displayed part of the word. After recovering the bit from its residue we count the bits over the integers. We will arrange that each cross comparison used for decoding is made variable just once in the full word.

\begin{ex}
For $P=\{a,b,c\}$ and $Q=\{x,y,z\}$ consider $b\,y\,a\,z\,c\,x$. Record $1$ in position $(u,v)$ when $u\in P$ precedes $v\in Q$. With the indicated row and column order the matrix is
\[
 \begin{array}{c|ccc|c}
    &x&y&z&\text{sum}\\ \hline
  a&1&0&1&2\\
  b&1&1&1&3\\
  c&1&0&0&1\\ \hline
  \text{sum}&3&1&2&
 \end{array}
\]
Reading rows in decreasing order of their sums and columns in increasing order recovers the two lists. Within-color comparisons can be discarded. Their possible contribution in other rounds is the reason for discarding them.
\end{ex}

\subsection{A schedule for repeated occurrences}

For even $K$, the complete graph on $K$ colors has $K-1$ pairwise disjoint perfect matchings. For clarity, identify the colors with $\{\infty\}\cup\mathbb Z/(K-1)$. For each residue $j$ pair $\infty$ with $j$ and pair $j+i$ with $j-i$ for $1\le i\le (K-2)/2$. Each pair of distinct finite residues has a unique midpoint, so the schedule covers every edge exactly once.

\begin{lem}[Prescribed multiplicities]\label{perm}
Let $n$ indices have multiplicities $c_i$ with $0\le c_i\le C$, where $C$ is a fixed positive integer. Let $L=\sum_i c_i$ and fix a sign for each index. There is a family of strings with these multiplicities and distinct formal inversion vectors, of size at least
\begin{equation}\label{permcount}
 p^{L\log_p n-O_{p,C}(n)}.
\end{equation}
The same family works under every sign assignment and every ordered basis.
\end{lem}
\begin{proof}
Fix an even $K>C$. Group the indices by positive multiplicity $j$, writing $n_j$ for the size of group $j$. Inside it form $K$ color classes, each of size $h_j=\lfloor n_j/K\rfloor$. Give the fewer than $K$ remaining indices their prescribed occurrences in a fixed string.

In group $j$ use $j$ rounds of the matching schedule. In each round concatenate one alternating word for each matched pair of color classes. The order of the pairs and the choice of first color are fixed. All permutations within the alternating words can be chosen independently. Every colored index occurs once per round. Concatenate the groups in a fixed order and append the fixed string.

For two indices in colors matched in a given round, all comparisons crossing a round boundary have fixed total contribution. Within each other round the two indices are in different matched pairs, whose order has been fixed. Hence the corresponding coefficient of \eqref{vector}, after removal of the fixed contribution and multiplication by a known sign, specifies their comparison in the one round. The two possible values differ by a unit even for $p=2$. The alternation observation recovers every order used to make the string.

There are
\[
 \prod_{j=1}^{C}(h_j!)^{Kj}
\]
strings. To estimate this expression put $a_j=K h_j$ and use $\log(h!)\ge h\log h-h$ for $h\ge1$, with $0\log 0=0$. The logarithm of the product is at least
\[
 \sum_{j=1}^C j a_j\log n
 -\sum_{j=1}^C j a_j\log(n/a_j)
 -(1+\log K)\sum_{j=1}^C j a_j.
\]
The first term differs from $L\log n$ by at most $K C(C+1)\log n/2$. Each $a_j\log(n/a_j)$ is at most $n/e$. The last term is $O_C(n)$ in absolute value. Divide by $\log p$ to obtain \eqref{permcount}.
\end{proof}

\begin{rem}
A direct product of many unrestricted permutations of the same alphabet would give enough strings, but their formal vectors could add to the same value. In the schedule each pair of different colors carries information for only one round. This allows the proof to ignore collisions in the other coordinates. All of the reasoning takes place before the map to the actual group is applied.
\end{rem}

\subsection{Choosing counts and setting aside some letters}

We shall keep the pair coordinates among a small suffix of the basis unexposed. Let
\[
 s=\lceil3\sqrt d\rceil,\qquad n=d-s.
\]
Only large $d$ will be used. Call the last $s$ indices reserved, and write $\calR$ for the pairs of reserved indices. Thus
\begin{equation}\label{reserve}
 |\calR|=\binom s2\ge d,\qquad |\calR|=O(d).
\end{equation}
For each basis $e$ let $U_e^0$ be the span of all $u_{ij}$ with $(i,j)\notin\calR$. A family varying only the first $n$ letters, with any fixed suffix, has differences in $U_e^0$.

\begin{prop}[Words at the transition]\label{wordsnear}
Fix $A>0$. If $0\le m\le A d\lambda$, then for each ordered basis, $v\in V$ and each convention $\sigma$, there is a word family with the following properties.
\begin{enumerate}
\item All words project to $v$, have fixed multiplicities and signs, and have length at most $L_\sigma(d,m)+O_p(\sqrt d)$.
\item Their formal difference set $\calA_e$ lies in $U_e^0$ and satisfies
\[
 \log_p|\calA_e|\ge m-C_0d
\]
for a constant $C_0$ depending only on $p,A$.
\item The families and reference words can be fixed before choosing $B$.
\end{enumerate}
\end{prop}
\begin{proof}
Take shortest signed or positive representatives of the first $n$ coordinates of $v$ as in Section~\ref{lower}. Thus $v_i=\eta_i c_i$ in $\F$ with $0\le c_i\le b_\sigma$ and all $\eta_i=1$ when $\sigma=+$. Break ties deterministically. Write $H=L_\sigma(d,m)$. The initial sum $L_0$ of the first $n$ counts is at most $H$.

Add $p$ copies at a time to these counts, cycling through the $n$ indices in order, until the sum $L$ first reaches or exceeds $H$. This does not change the quotient vector. We have
\[
 H\le L<H+p,\qquad
 c_i\le b_\sigma+p\left\lceil\frac{H+p}{pn}\right\rceil
\]
for the resulting counts. As $n\ge d/2$ for large $d$, the right side is bounded in terms of $p,A$. Apply Lemma~\ref{perm} to these indices and append a fixed shortest coordinate word on the reserved indices. This adds at most $b_\sigma s$ letters.

The common suffix makes no contribution to differences. By the lemma and $L=O_{p,A}(d)$,
\[
 \log_p|\calA_e|\ge L\log_p n-O_{p,A}(d)
 \ge H\lambda-O_{p,A}(d)\ge m-O_{p,A}(d).
\]
Here $\log_p(d/n)=O_p(d^{-1/2})$. Every choice in this construction uses only the coordinates of $v$ in the given ordered basis, the convention and the dimensions.
\end{proof}

At $p=2$ and $v=0$ the first nontrivial counts are two. Pairs of rounds therefore already matter at the point where $H=d$. In the directed odd-prime case, a vector with all entries $-1$ uses $p-1$ occurrences per index even before adding copies. Lemma~\ref{perm} treats both cases without a separate assumption about how often a typical coordinate occurs.

\section{Large images in all bases}\label{large}

We choose $B$ uniformly from the vector space of linear maps $U\to W$. In any fixed basis of $U$, the images of the basis vectors are independent uniform elements of $W$. In particular this is so for the pair coordinates of any fixed ordered basis $e$ of $V$. Statements for different bases can be dependent.

\subsection{A bound for a single fiber}

The following estimate uses no property of inversion vectors. It is useful when many changes of coordinates must be considered simultaneously. Linear hashing with stronger control of individual loads has been studied by Dhar and Dvir \cite{DD} and Jaber, Kumar and Zuckerman \cite{JKZ}. Here the allowed loss in the image size is quite large, and the small failure probability is essential.

\begin{lem}\label{fiber}
Let $\calA$ be a nonempty fixed subset of a finite dimensional $\F$-space, let $a=\log_p|\calA|$ and let $B$ be a uniform linear map to $\F^m$. Suppose $r$ is a positive integer and $a-m+t\ge r$. Then
\begin{equation}\label{fiberformula}
 \PP\{|B(\calA)|<p^{m-t}\}\le 2^r p^{m-rt}.
\end{equation}
\end{lem}
\begin{proof}
If the event holds, one fiber contains more than $M=p^{a-m+t}$ members of $\calA$. Among them one can choose at least $(M/2)^r$ ordered linearly independent $r$-tuples. At the $i$-th choice fewer than or equal to $p^{i-1}\le M/2$ elements are forbidden by linear dependence.

For any fixed independent tuple, the $r$ images are independent and uniform, so the probability of all images being equal is $p^{-m(r-1)}$. The expected number of independent tuples in $\calA$ with equal images is at most $p^{ar-m(r-1)}$. Dividing by $(M/2)^r$ proves \eqref{fiberformula}.
\end{proof}

No integrality of $a$ is required. If $m\le t$, the image-size assertion holds without any probability estimate. The proof also explains why pairwise collision counting alone would be wasteful. The factor $p^{-rt}$ in \eqref{fiberformula} allows us to take $t$ of order $d$ even after paying for all ordered bases.

\begin{cor}\label{allimages}
Suppose $m\le D$ and for each ordered basis $e$ there are at most $2p^d$ predetermined nonempty sets $\calA_e\subseteq U_e^0$, each of cardinality at least $p^{m-C_0d}$ with $C_0\ge0$. Put
\begin{equation}\label{tdef}
 t=(C_0+5)d.
\end{equation}
With probability tending to one, every one of their images under $B$ has density at least $p^{-t}$ in $W$.
\end{cor}
\begin{proof}
Use $r=d$ and sum \eqref{fiberformula} over at most $2p^{d+d^2}$ sets. The failure probability is at most
\[
 2^{d+1}p^{d^2+d+m-(C_0+5)d^2},
\]
which tends to zero uniformly in $m\le D$. The family for a single basis only uses the images of the unreserved pairs. In particular its image-size test can be performed without examining the reserved images for that basis.
\end{proof}

\subsection{Spanning without the reserved pairs}

The crude estimate $p^{m-\dim U_e^0}$ on failure of surjectivity for a fixed $e$ is insufficient for the union over bases. The subspace $U_e^0$ has a simpler parametrization. If $V_0$ is spanned by the first $d-s$ basis vectors, then
\[
 U_e^0= V_0\wedge V
       =\ker\left(\bigwedge\nolimits^2 V
                 \longrightarrow\bigwedge\nolimits^2(V/V_0)\right).
\]
Here $V_0\wedge V$ denotes the linear span of wedges with the first argument in $V_0$. All assertions follow by completing a basis of $V_0$.

\begin{lem}\label{spanning}
For all sufficiently large $d$ and
\begin{equation}\label{gap}
 0\le m\le D-d^{7/4},
\end{equation}
the probability that $B(U_e^0)=W$ for every $e$ tends to one uniformly in $m$.
\end{lem}
\begin{proof}
There are at most $p^{ds}$ subspaces of codimension $s$ in $V$, by specifying $s$ linear equations. For each one, $V_0\wedge V$ has dimension $D-\binom s2$. For any nonzero linear functional $\xi$ on $W$, the probability that $\xi B$ vanishes on this space is $p^{-D+\binom s2}$. Summing over subspaces and functionals gives an upper bound
\[
 p^{ds+m-D+\binom s2}.
\]
By \eqref{reserve}, $ds+\binom s2=O(d^{3/2})$. The bound tends to zero under \eqref{gap}.
\end{proof}

The power $7/4$ is chosen only to separate two elementary estimates. In the omitted range the entire commutator group can be written at nearly optimal cost directly, even if every formal commutator is independent.

\subsection{Completing a large covered set}

We record the last probabilistic step separately. It allows the method of enlarging the image to depend on its geometry.

\begin{lem}[Independent translations]\label{finalcover}
For each $e$ and each of at most $2p^d$ indices for that basis, let $T\subseteq W$ be any set determined by the unreserved images of the basis. The sets may depend on $e$. With probability tending to one, the following implication holds simultaneously for all these sets:
\[
 \frac{|W\setminus T|}{|W|}\le p^{-3d}
 \quad\Longrightarrow\quad
 W=\bigcup_{(i,j)\in\calR}(T+z_{ij}).
\]
\end{lem}
\begin{proof}
Fix $e$, an index and $w\in W$. Expose the unreserved images. If the hypothesis holds, the conditional probability that $w$ misses all the translates is at most $p^{-3d|\calR|}$, since the remaining images are independent and uniform. If the hypothesis fails there is no failure of the implication. Thus the unconditional probability that some implication fails is at most
\[
 2p^{d^2+d+m-3d|\calR|}\le 2p^{d^2+d+D-3d^2}=o(1).
\]
\end{proof}

In this lemma it would be unsafe to condition first on success of the tests for every basis. The coordinates set aside for a particular basis can be exposed by many of those tests. We apply the lemma to the original probability space and intersect its conclusion with the other high-probability events only at the end.

\section{Short corrections by Fourier expansion}\label{fourier}

We enlarge a set $S\subseteq W$ of density at least $p^{-t}$ to a set whose complement has density at most $p^{-3d}$. The enlarging set must consist of sums of unreserved pair images and must be determined without using any reserved image. Throughout this section assume
\begin{equation}\label{spectrange}
 0\le m\le d\lambda^4,\qquad t=C_1d
\end{equation}
with $C_1$ fixed. For large $d$ this range is contained in \eqref{gap}.

A random list of sufficiently many group elements usually defines a graph with small nonconstant eigenvalues. This principle is at the heart of the Alon--Roichman theorem \cite{AR}. In our problem changing the basis of $V$ changes the list. A bound on every single nontrivial eigenvalue with a failure probability small enough for every basis would be too expensive. Instead we bound the dimension spanned by the exceptional frequencies. A sum of a few more commutators can make their Fourier multipliers exactly zero.

\subsection{Exceptional frequencies}

For a fixed $e$ let $M_0=D-\binom s2$ and write $z_1,\dots,z_{M_0}$ for the unreserved images in lexicographic order of their pairs. Denote by $W^*$ the dual vector space, and by
\[
 \chi_\xi(w)=\exp(2\pi i\,\xi(w)/p)
\]
the character for $\xi\in W^*$. The residue can be represented by any integer. Put
\[
 \mu_e=\frac1{2M_0}\sum_{j=1}^{M_0}(\delta_{z_j}+\delta_{-z_j}),
 \qquad
 \widehat\mu_e(\xi)=\frac1{M_0}\sum_j
       \cos\left(\frac{2\pi\xi(z_j)}p\right).
\]
These formulas count repetitions, including occurrences of zero. We use $\widehat\nu(\xi)=\sum_w\nu(w)\overline{\chi_\xi(w)}$ for a probability measure. The support of any $k$-fold convolution of $\mu_e$ consists of corrections of size at most $k$.

\begin{lem}[Small dimension of exceptions]\label{bad}
Under \eqref{spectrange}, with probability tending to one the following holds for every $e$. The subspace
\[
 E_e=\lin_{\F}\{\xi\ne0:|\widehat\mu_e(\xi)|>d^{-1/4}\}
\]
has dimension less than $h=\lceil d^{2/3}\rceil$.
\end{lem}
\begin{proof}
For fixed $e$ and nonzero $\xi$, the cosines in the average are independent, centered and between $-1$ and $1$. Centering follows by summing all $p$-th roots of unity. The exponential bound for such variables gives
\begin{equation}\label{cost}
 \PP\{|\widehat\mu_e(\xi)|>d^{-1/4}\}
      \le 2\exp(-M_0 d^{-1/2}/2).
\end{equation}
Indeed if $Y$ is centered and in $[-1,1]$, convexity between the endpoints gives $\E e^{uY}\le \cosh u\le e^{u^2/2}$. Multiply these estimates and use Markov's inequality at $u=d^{-1/4}$ for the upper tail and at its negative for the lower tail. This is the bounded-variable argument of Hoeffding \cite{Hoeff}.

Suppose $\xi_1,\dots,\xi_h$ are independent linear functionals. The map they define from $W$ to $\F^h$ is onto. Thus the entire rectangular array $\xi_i(z_j)$ has independent uniform entries. In particular the $h$ events bounded in \eqref{cost} are independent for this tuple. If $\dim E_e\ge h$, one can select $h$ independent members of the exceptional set itself. The union bound over bases and ordered tuples is at most
\[
 p^{d^2+mh}\,2^h \exp(-h M_0d^{-1/2}/2).
\]
For $m<h$ the event is impossible. Otherwise $mh=O(d^{5/3}\lambda^4)=o(d^2)$ while $hM_0d^{-1/2}$ has order $d^{13/6}$. This proves the assertion.
\end{proof}

The independence in this proof holds for a linearly independent tuple of functionals. Treating arbitrary distinct characters as independent would fail already for $\xi$ and $-\xi$ at an odd prime.

\subsection{Eliminating a subspace}

\begin{lem}\label{kill}
Suppose the $z_j$ span $W$ and $\dim E_e=r_0$. There is a probability measure $\nu$ on corrections of size at most $r_0$ using these images such that
\[
 \widehat\nu(0)=1,\qquad
 \widehat\nu(\xi)=0\quad(0\ne\xi\in E_e).
\]
It can be chosen from the unreserved images alone.
\end{lem}
\begin{proof}
The evaluation map $W\to E_e^*$ is onto. Since the $z_j$ span $W$, some $r_0$ of their evaluations form a basis of $E_e^*$. Use the first such list in lexicographic order. Let $\nu$ be the law of the sum of the selected vectors with independent uniform coefficients in $\F$. Every nonzero $\xi\in E_e$ has a nonzero evaluation on at least one selected vector. Averaging that coefficient gives zero. For $r_0=0$ take the atom at zero.
\end{proof}

For $k\ge1$ let $\rho=\nu*\mu_e^{*k}$. By the preceding lemma and the definition of $E_e$,
\begin{equation}\label{multiplier}
 |\widehat\rho(\xi)|\le d^{-k/4}\qquad(\xi\ne 0).
\end{equation}
The measure depends on $e$ and $B$. Any set $S$ may be used with this same measure, including an image under the very same $B$.

\begin{prop}[Expansion in the small dimension range]\label{expand}
Assume spanning and the conclusion of Lemma~\ref{bad} at $e$. For every $S\subseteq W$ of density $\alpha\ge p^{-t}$ and
\[
 k=\left\lceil\frac{2(t+3d)}{\lambda}\right\rceil
\]
one has
\[
 |W\setminus(S+\operatorname{supp}\rho)|\le p^{-3d}|W|.
\]
Every member of $\operatorname{supp}\rho$ is a correction of size at most $h+k=O_{p,C_1}(d/\lambda)$.
\end{prop}
\begin{proof}
Use normalized counting measure for functions on $W$. For a function $g$ write
\[
 \widehat g(\xi)=|W|^{-1}\sum_{w\in W}g(w)\overline{\chi_\xi(w)}.
\]
The characters form an orthonormal basis by summation of roots of unity. Convolution by a probability measure $\rho$ acts on functions by
\[
 (\rho*g)(w)=\sum_z\rho(z)g(w-z).
\]
Its Fourier multiplier is the unnormalized transform of the measure defined above. Thus by Parseval and \eqref{multiplier},
\[
 \begin{aligned}
 \|\rho*\one_S-\alpha\|_2^2
 &=\sum_{\xi\ne0}|\widehat\rho(\xi)|^2
               |\widehat{\one_S}(\xi)|^2\\
 &\le d^{-k/2}\alpha(1-\alpha).
 \end{aligned}
\]
At each point outside $S+\operatorname{supp}\rho$ the squared difference is $\alpha^2$. Dividing the bound by this quantity gives an exceptional fraction at most
\[
 d^{-k/2}\alpha^{-1}\le p^{-k\lambda/2+t}\le p^{-3d}.
\]
Finally, $h=O(d/\lambda)$ and the bound on $k$ follows from $t=C_1d$. Adding a support point of $\nu$ and $k$ support points of $\mu_e$ uses at most the asserted number of terms.
\end{proof}

The mean square estimate alone allows many uncovered points. For example, at $m$ near $d\lambda$ the exceptional fraction $p^{-3d}$ still permits an exceptional set of exponential size. This is where the independent translations of Lemma~\ref{finalcover} will enter.

\section{Attainment at the transition and at prescribed order}\label{attain}

\begin{thm}\label{transition}
Fix $A>0$ and $p$. Uniformly for $0\le m\le A d\lambda$ a uniform map $B:U\to W$ is, with probability tending to one, onto and satisfies
\begin{equation}\label{transitionbound}
 \dd^\sigma(G_B)\le L_\sigma(d,m)+O_{p,A}(d/\lambda)
\end{equation}
simultaneously for both conventions. The conclusion holds for any choice of the bilinear lift in \eqref{group}.
\end{thm}
\begin{proof}
For each $e$ use the two families of Proposition~\ref{wordsnear} for every $v$. There are at most $2p^d$ families per basis. Use the same $C_0$ for all, and set $t=(C_0+5)d$. With probability tending to one the image-size assertion of Corollary~\ref{allimages}, the spanning assertion of Lemma~\ref{spanning} and the dimension bound of Lemma~\ref{bad} hold simultaneously.

For each family form $T$ from the corresponding image $S=B(\calA_e)$ by adding the support in Proposition~\ref{expand}. If the tests at this basis fail, set $T=\varnothing$ for the affected index. This convention defines $T$ on the whole probability space using only unreserved images for this basis. Apply Lemma~\ref{finalcover}. With probability tending to one all its implications hold in addition to the preceding three assertions.

On this intersection, $W$ is covered by each $S$ and corrections of size at most $h+k+1$. The $1$ is for one reserved commutator. Proposition~\ref{translate} gives a length bound
\[
 L_\sigma(d,m)+O_p(\sqrt d)+4p^2(h+k+1)
       =L_\sigma(d,m)+O_{p,A}(d/\lambda).
\]
This uses only pair images and the bound on powers of individual lifts. Spanning also gives surjectivity.
\end{proof}

Proposition~\ref{lbprofile} now proves \eqref{fine}. We derive the order result before giving the argument for larger prescribed commutator subgroups.

\begin{proof}[Proof of Theorem~\ref{main}]
Choose the least integer $d\ge2$ with
\[
 (p-1)d\log_p d\ge N.
\]
Let $m=N-d$. For large $N$ one has $d\to\infty$, $d=o(N)$ and $0<m\le\binom d2$. The derivative of $(p-1)x\log_p x$ on $[d-1,d]$ is $O_p(\log d)$. By minimality,
\begin{equation}\label{choose}
 N=(p-1)d\lambda+O_p(\lambda).
\end{equation}
In particular $m\le (p-1)d\lambda$. Apply Theorem~\ref{transition} to get a group $G$ of order exactly $p^N$ with
\[
 \dd(G)\le \dd^+(G)\le(p-1)d+O_p(d/\lambda).
\]
It follows from \eqref{choose} that
\[
 \frac{N}{\dd^+(G)}\ge\lambda-O_p(1).
\]
Taking logarithms in \eqref{choose} gives
\[
 \log_p N=\lambda+\log_p\lambda+\log_p(p-1)+o(1).
\]
In particular $\lambda/\log_p N\to1$, so
\[
 \lambda=\log_p N-\log_p\log_p N+O_p(1).
\]
Together with Corollary~\ref{lowerglobal} these estimates prove \eqref{order}. Lemma~\ref{groupfacts} gives the exponent and class. The same corollary for arbitrary $n$ and the upper examples for any single prime give \eqref{liminf}.
\end{proof}

\begin{cor}[The next term in length]\label{second}
Put $H=\log_p N$. For either minimum $M$ of Theorem~\ref{main},
\[
 M=\frac{N}{H}+\frac{N\log_p H}{H^2}
       +O_p\left(\frac{N}{H^2}\right).
\]
\end{cor}
\begin{proof}
For $x=\log_p H+O_p(1)$ use
\[
 \frac1{H-x}=\frac1H+\frac{x}{H^2}
                +\frac{x^2}{H^2(H-x)}.
\]
The last term is $o(H^{-2})$.
\end{proof}

The choice of the directed quotient bound $p-1$ in \eqref{choose} gives the directed upper bound without requiring any asymptotic comparison between the two metrics. For odd primes one could instead use $\lfloor p/2\rfloor$ when optimizing only the undirected diameter. These two choices can have different generator ranks while giving the same first two terms in length.

\section{Prescribing commutators by a triangular construction}\label{gray}

We turn to larger $m$. The central issue is now how many letters are needed to set a long list of formal inversion coordinates. A walk through digit vectors will set many comparisons per data letter. Its implementation has a useful feature for the directed problem. Every move of the walk can be made by increasing a coordinate by one modulo $p$.

\subsection{A directed Gray cycle}

We use elementary terminology from combinatorial Gray codes, surveyed by M\"utze \cite{Mutze}. The states in the following cycle are vectors of residues and a step is a positive coordinate move. For general results on products of directed cycles see Curran and Witte \cite{CW}.

\begin{lem}\label{graycycle}
For every $b\ge1$ there is a cyclic listing of $\F^b$ starting at zero, visiting each state once, and moving from each state to its successor by adding one coordinate vector.
\end{lem}
\begin{proof}
In dimension one use $0,1,\ldots,p-1$. Suppose the moves in dimension $b-1$ form a cyclic list of length $q=p^{b-1}$, with last move $e_j$. Execute the first $q-1$ moves, then move in the new coordinate. Repeat this block $p$ times. In each layer the first $q$ states are a translate of the previous listing. The displacement of an entire block is $-e_j+e_b$. Hence the successive layers are distinct and the final point after $p$ blocks is the origin. This gives the induction.
\end{proof}

Write a letter $i$ for the move adding $e_i$ in this cycle. At every stage the prefix counts of the letters, reduced modulo $p$, give the current state. The entire cycle uses a multiple of $p$ copies of each letter.

\begin{ex}[Two ternary coordinates]
For $p=3$ the construction gives the move word $112112112$. Its states before the successive moves are
\[
 (0,0),(1,0),(2,0),\quad
 (2,1),(0,1),(1,1),\quad
 (1,2),(2,2),(0,2).
\]
Insert a letter $3$ just before the move at state $(0,1)$. Four moves of the first type and one of the second have occurred. Relative to inserting at the beginning, the formal differences on $(1,3)$ and $(2,3)$ are $0$ and $1$. Both are read in $\mathbb F_3$.
\end{ex}

\subsection{One block and its interference}

Take an increasing interval $I$ of $b$ indices and a set $J$ of larger indices. The letters from $I$ will run through Lemma~\ref{graycycle}. For each $j\in J$, choose a state $v_j\in\F^I$. Immediately before the move at a state insert the letters assigned to it in increasing order. Use all positive letters. The length of the resulting word is
\begin{equation}\label{blockcost}
 p^b+|J|.
\end{equation}
Its multiplicities are fixed. As reference word take the one with all assignments zero.

\begin{lem}\label{blocklem}
For each $i\in I$ and $j\in J$, the formal difference on $u_{ij}$ equals $(v_j)_i$. The difference on any pair in $I$ is zero. All remaining possibly nonzero differences are on pairs in $J$.
\end{lem}
\begin{proof}
The insertion of $j$ removes one inversion with $i$ for each $i$-move preceding it, compared with its reference position. The negative sign in \eqref{vector} therefore gives the indicated coordinate. The order of the moving letters does not change. Only the inserted letters can change their relative order with one another.
\end{proof}

For two inserted letters the relative order may change in a way determined by both assignments. Independently setting their own pair coordinate in this same block is generally impossible. We will leave these pairs for later stages.

\subsection{Several blocks}

Fix $n\le d$ and a positive integer $b<n$. Split the first $n$ indices into successive blocks $I_1,\ldots,I_q$ of size $b$, except possibly the last, where $q=\lceil n/b\rceil$. Write $J_i=\bigcup_{k>i}I_k$. For each $i<q$ form the preceding word on $I_i,J_i$. Use a prefix of $a$ such stages, $0\le a\le q-1$, concatenated in increasing order. Let
\[
 \mathcal C_a=\bigcup_{i=1}^a(I_i\times J_i),\qquad
 P_a=|\mathcal C_a|=\sum_{i=1}^a b(n-ib).
\]
All the pairs in $\mathcal C_a$ are oriented with the smaller index first.

\begin{prop}[Triangular prescription]\label{tri}
The projection of the formal difference vector to $\mathcal C_a$ is a bijection from the set of assignments onto $\F^{\mathcal C_a}$. In particular the formal difference set has exactly $p^{P_a}$ elements and the common word length is
\begin{equation}\label{triell}
 P_a/b+a p^b .
\end{equation}
\end{prop}
\begin{proof}
At stage $i$, the pairs in $I_i\times J_i$ have a contribution determined by stages $1,\ldots,i-1$. Their contributions crossing a stage boundary cancel by fixed multiplicities. Stage $i$ gives the columns $v_j$ of Lemma~\ref{blocklem}. No subsequent stage uses any letter of $I_i$. Thus subtracting the known earlier contributions from the desired coordinates uniquely determines all the assignments of stage $i$. Induction proves both existence and uniqueness. Sum \eqref{blockcost} over the stages.
\end{proof}

The construction is triangular only on the prescribed pairs. At full length it still leaves within-block pairs. Their number is at most $n(b-1)/2$. This loss is negligible in a dense commutator group, but omitting the loss entirely would give an incorrect surjectivity assertion.

\subsection{All coordinates in the dense range}

Use $n=d$ with no reserved indices in the next statement. Set
\begin{equation}\label{bchoice}
 b=\lfloor\lambda-\log_p\lambda\rfloor
\end{equation}
for all sufficiently large $d$. In particular $p^b\le d/\lambda$ and $b/\lambda\to1$.

\begin{thm}[Deterministic upper bound]\label{dense}
For every $G\in\calG_p(d,m)$,
\begin{equation}\label{densebound}
 \dd^+(G)\le
 \frac{D}{b}+\frac{d}{b}p^b+2p^2d(b-1)+(p-1)d .
\end{equation}
In particular, if $m/D\to1$, every such group satisfies
\[
 \dd(G)\sim\dd^+(G)\sim D/\lambda .
\]
\end{thm}
\begin{proof}
Let $e$ be an ordered basis obtained from the given generating set. Use all $q-1$ stages. Reference words, including their multiplicities, are fixed before addressing the target. Append to each possible word a common positive suffix of length at most $(p-1)d$ so that the projection of the resulting words agrees with the target. This is possible even though the original word can project to a nonzero vector.

Take the central difference of the target from the resulting reference value and choose any preimage $u\in U$ under $B$. Use Proposition~\ref{tri} to set every coordinate of the formal difference on cross-block pairs equal to the corresponding coordinate of $u$. Subtract the \emph{entire} resulting formal difference from $u$. What remains is supported within blocks. For each of the at most $d(b-1)/2$ remaining pairs write the required commutator with a coefficient as in Section~\ref{words}. This costs at most $2p^2d(b-1)$ letters. The rest of the bound follows from \eqref{triell} and $q-1\le d/b$.

Here $d p^b/b=O_p(d^2/\lambda^2)$ and $db=o(d^2/\lambda^2)$. Apply \eqref{countp} and $m\sim D$ to obtain the last assertion.
\end{proof}

The use of the entire difference in this proof is important. Inversions from an early stage can make a nonzero contribution to a later within-block pair even if the desired value of that pair is zero. A final correction with respect to the actual word handles precisely this discrepancy.

\subsection{Groups with a central power subgroup}

The preceding argument works with extra central directions generated by $p$-th powers. We state the extension because the free groups of \cite{Bay} have such directions.

\begin{prop}\label{frattini}
Suppose $G$ is a finite $p$-group with $P=G^p[G,G]$ central and elementary abelian, and $\dim_{\F}G/P=d$. Here $G^p$ is the subgroup generated by $p$-th powers. For $b$ as in \eqref{bchoice},
\[
 \dd^+(G)\le
 \frac{D}{b}+\frac{d}{b}p^b+2p^2d(b-1)+(p^2-1)d .
\]
If $\log_p|G|=D+O(d)$ then
\[
 \dd(G)\sim\dd^+(G)\sim \frac{d^2}{2\log_p d}.
\]
\end{prop}
\begin{proof}
Choose $x_1,\ldots,x_d$ from the generating set projecting to a basis of $G/P$. Every group element is a product of these lifts followed by an element of $P$. Since $P$ is central, all commutators are products of commutators of these lifts. Since $P$ has exponent dividing $p$, taking a $p$-th power removes any factor from $P$. Passing to the abelianization shows that $P/[G,G]$ is generated by the images of $x_i^p$. This proves in particular that the chosen lifts generate $G$.

The formal vector calculation applies with $W$ replaced by $[G,G]$ and the domain of $B$ based on $G/P$. Given a target, first choose the common suffix in $G/P$ as before. The remaining difference lies in $P$. Modulo $[G,G]$ it can be written using at most $p-1$ copies of each $x_i^p$. Append these powers to the suffix. This costs at most $p(p-1)d$ more letters and puts the remaining difference in $[G,G]$. The words now differ from the reference exactly as before. Apply the triangular prescription and the within-block correction. Each element has order dividing $p^2$ as its $p$-th power belongs to $P$.

For the lower bound count words in these $d$ lifts. The numerator in the volume bound is $\log_p |G|=D+O(d)$ and the denominator is at most $\log_p(2d+1)$. This matches the upper leading term.
\end{proof}

For the free Frattini-class-two $p$-group $H_{p,d}$ of \cite[\S3]{Bay}, $\log_p |H_{p,d}|=D+2d$. Substituting this value gives
\begin{equation}\label{free}
 \frac{\dd^\sigma(H_{p,d})\log\log |H_{p,d}|}{\log |H_{p,d}|}
      \longrightarrow 2 .
\end{equation}
The same leading length holds for either convention. A fixed prime in this statement is essential to the uniform cost estimates used for inverses and powers.

\subsection{Stopping partway through the construction}

Return to $s=\lceil3\sqrt d\rceil$ reserved indices and $n=d-s$. With $b$ as in \eqref{bchoice}, the maximum number of prescribed pairs satisfies
\[
 P_{q-1}\ge\binom n2-\frac{n(b-1)}2
        \ge D-O_p(d^{3/2}+d\lambda).
\]
Consequently $P_{q-1}\ge m$ whenever \eqref{gap} holds and $d$ is large. We derive a bound uniform in the stopping place.

\begin{lem}\label{stop}
For $0<m\le D-d^{7/4}$, every basis has a positive word family using only the first $n$ indices with fixed multiplicities and with at least $p^m$ formal differences. Its common length is at most
\begin{equation}\label{stoplength}
 \frac m\lambda+
 O_p\left(d+\frac{m\log\lambda}{\lambda^2}\right).
\end{equation}
All choices can be made before selecting $B$.
\end{lem}
\begin{proof}
Take $a$ least with $P_a\ge m$. Each stage adds at most $bd$ pairs, so $P_a<m+bd$. The identity
\[
 P_a=ab\left(n-\frac{(a+1)b}{2}\right)
\]
and $ab\le n$ show that $P_a\ge ab(n-b)/2$. Thus for large $d$,
\[
 a\le\frac{4P_a}{bd}\le\frac{4m}{bd}+4.
\]
Apply \eqref{triell} to get
\[
 \frac{P_a}{b}+a p^b
 \le \frac m b +d+\frac{4m}{b\lambda}+\frac{4d}{\lambda}.
\]
Now $\lambda-b\le\log_p\lambda+1$ and $b\ge\lambda/2$ eventually. The estimate follows. All the varying comparisons are between unreserved indices.
\end{proof}

The additive $d$ in \eqref{stoplength} reflects the use of a whole last stage and will be harmless for $m\gg d\lambda$ in the sense $m/(d\lambda)\to\infty$. At the transition it is of the same order as the proposed answer. This explains the need for the permutation construction there.

\section{Larger dimensions and the full range}\label{allrange}

For very large $m$ a simpler way of enlarging the projected image is available. Once the unreserved pair images span, choose a basis of $W$ from them. Distance to a dense subset in these coordinates has small expectation and short tails. The resulting cost is higher than the Fourier cost near the transition, but remains negligible relative to $m/\lambda$ for large $m$.

\subsection{Distance to a large set}

\begin{lem}\label{distance}
Let $S$ be a subset of $\F^m$, $m\ge1$, with density at least $p^{-t}$. In any fixed system of linear coordinates let $D_S$ denote Hamming distance to $S$. For any $a>0$, a uniform vector $Z$ satisfies
\begin{equation}\label{distancebound}
 \PP\left\{D_S(Z)>\sqrt{mt\log p/2}+\sqrt{ma\log p/2}\right\}
 \le p^{-a}.
\end{equation}
\end{lem}
\begin{proof}
The coordinates of $Z$ are independent uniform field elements. Changing one coordinate changes $D_S$ by at most one. We give the bounded differences proof \cite{McD} to specify the constants, which also apply for nonbinary alphabets.

Reveal the coordinates successively and write $Y_i$ for the conditional expectation of the distance after $i$ reveals. For each history of $i-1$ coordinates, the possible values of $Y_i$ lie in an interval of length at most one. Indeed use identical future coordinates for two choices of the $i$-th coordinate. The increment $Y_i-Y_{i-1}$ therefore has conditional mean zero and conditional range of length at most one.

If $X$ has mean zero and lies in an interval of length one then
\[
 \E e^{uX}\le e^{u^2/8}.
\]
To see this, set $K(u)=\log\E e^{uX}$. Its second derivative is the variance of $X$ under the law weighted proportionally to $e^{uX}$. This variance is at most $1/4$ by measuring squared distance to the midpoint of the interval. Integrate twice from $K(0)=K'(0)=0$. Applying the estimate conditionally to the increments and taking expectations gives
\[
 \E\exp(u(D_S-\E D_S))\le \exp(mu^2/8).
\]
Optimizing the exponential bound with either sign gives upper and lower one-sided tails at distance $x\ge0$ of at most $\exp(-2x^2/m)$ each.

The lower tail at $x=\E D_S$ has probability at least $p^{-t}$ since $D_S$ vanishes on $S$. It follows that $\E D_S\le\sqrt{mt\log p/2}$. Use the upper tail with $x=\sqrt{ma\log p/2}$ to finish.
\end{proof}

In the basis selected from the $z_j$, changing a coordinate is adding a single scalar multiple of an unreserved pair image. Hence \eqref{distancebound} is a bound on the cost of enlarging an image. The distance estimate is deterministic as a statement about the fraction covered for every given set and every given choice of coordinates. Its proof introduces an auxiliary random vector independent of the choice of $B$.

\subsection{Two corrections for the stopped family}

\begin{prop}\label{middlerange}
Uniformly over the positive $m$ satisfying \eqref{gap}, with probability tending to one $B$ is onto and
\begin{equation}\label{middle}
 \dd^+(G_B)\le \frac{m}{\lambda}
     + O_p\left(d+\frac{m\log\lambda}{\lambda^2}\right).
\end{equation}
\end{prop}
\begin{proof}
Use Lemma~\ref{stop} for each basis. The formal difference set is contained in $U_e^0$ and has size at least $p^m$. Corollary~\ref{allimages} applies with $C_0=0$, $t=5d$. Require also the spanning of Lemma~\ref{spanning}. As in the proof of Theorem~\ref{transition}, define the set $T$ to be empty if the requisite local tests fail.

When $m\le d\lambda^4$, use Lemma~\ref{bad} and Proposition~\ref{expand} with $C_1=5$ on the successful local tests. This costs $O_p(d/\lambda)$ unreserved terms. In the other case select the first basis from the unreserved images and define $T$ to be the Hamming neighborhood of $S=B(\calA_e)$ of radius
\[
 R=\left\lceil\sqrt{5md\log p/2}+\sqrt{3md\log p/2}\right\rceil.
\]
By Lemma~\ref{distance} the missed fraction is at most $p^{-3d}$. Each member of $T$ uses an element of $S$ and at most $R$ unreserved terms. For $m>d\lambda^4$ one has
\[
 R=O_p(\sqrt{md})=O_p(m/\lambda^2).
\]
In each range the neighborhood is determined by unreserved images. Lemma~\ref{finalcover} therefore completes the coverage with one further term, uniformly in all bases. The total correction length has the order allowed in the error term of \eqref{middle}.

There is just one family per basis in this application. To obtain the quotient of a given target, append a common positive suffix of length at most $(p-1)d$ to this family. The difference set and all coverage estimates are unchanged by this operation. Apply Proposition~\ref{translate} together with \eqref{stoplength}.
\end{proof}

This argument uses the spectral estimate only at $m\le d\lambda^4$. Applying the union bound from Lemma~\ref{bad} for $m$ of order $d^2$ would introduce too many dual tuples. Conversely the Hamming radius at $m\asymp d\lambda$ would be of order $d\sqrt\lambda$, larger than the target length. The two estimates serve separate ranges.

\subsection{Uniformity and the endpoint}

\begin{proof}[Proof of Theorem~\ref{profile}]
For $m=0$ the quotient calculation is exact. The lower bounds for all $m$ were proved in Proposition~\ref{lbprofile}. When $m>D-d^{7/4}$ we have $m/D\to1$ uniformly over that interval. Theorem~\ref{dense} then suffices in both conventions. For existence take any surjection $B$ and use Lemma~\ref{groupfacts}.

In the remaining range, whenever $m/(d\lambda)\to\infty$, Proposition~\ref{middlerange} gives
\[
 \frac{\dd^+(G_B)}{m/\lambda}
 \le 1+O_p\left(\frac{d\lambda}{m}
                        +\frac{\log\lambda}{\lambda}\right)
\]
on a set of maps of probability tending to one. Here $m/\lambda$ is the larger term defining $L_\sigma$ in both conventions. On sequences where $m/(d\lambda)$ is bounded, Theorem~\ref{transition} applies with a fixed $A$. It proves the asserted additive error there.

For the uniform conclusion, suppose a fixed relative excess were unavoidable for one or the other convention on every group of the required exponent along some sequence of pairs $(d,m)$, with $d\to\infty$. Pass to a subsequence in one of the dense or remaining ranges. In the latter range the ratios $m/(d\lambda)$ either have a bounded subsequence or tend to infinity. The common upper examples in each of the cases just proved give a contradiction. This proves uniformity including the simultaneous choice of a group.
\end{proof}

\begin{cor}[Sublogarithmic diameter]\label{sublog}
For fixed $p$ and $d\to\infty$, there exist groups in $\calG_p(d,m)$ with
\[
 \dd^+(G)=o(\log|G|)
\]
if and only if $m/d\to\infty$. The same equivalence holds for $\dd$.
\end{cor}
\begin{proof}
Divide $L_\sigma(d,m)$ by $d+m$ and use Theorem~\ref{profile}. The term $m/((d+m)\lambda)$ always tends to zero. The term $b_\sigma d/(d+m)$ tends to zero exactly under the stated condition.
\end{proof}

The existence quantifier distinguishes Corollary~\ref{sublog} from the question of a uniform upper bound for all groups of given Frattini dimensions discussed in \cite[\S4]{Bay}. We return to the distinction below.

\section{A common group with many central quotients}\label{flags}

The estimates above allow simultaneous choices of the commutator map at different output dimensions. This gives compatible examples rather than just a choice for each pair $(d,m)$. We first give a counting statement with a precise probability model.

\subsection{Choosing a coordinate system on the full center}

Let $U=\bigwedge^2 V$ as before. A linear isomorphism
\[
 C:U\longrightarrow\F^D
\]
specifies $D$ ordered coordinates on $U$. For a subset $I\subseteq [D]=\{1,\ldots,D\}$ write $C_I$ for $C$ followed by projection onto these coordinates in their original order. In \eqref{group}, choose the bilinear lift for $C$ by the strictly upper triangular prescription in one fixed basis of $V$. Use its coordinate projections for all $C_I$.

For $I\subseteq J$, the map
\[
 (v,w)\longmapsto (v,w|_I)
       \quad\text{from }G_{C_J}\text{ to }G_{C_I}
\]
is a surjective homomorphism with central kernel. The fixed-basis choice just made ensures literal compatibility including at $p=2$. We will also write $[0]=\varnothing$.

\begin{thm}[Nested examples]\label{flagthm}
Fix $p$. For each sufficiently large $d$ there is an isomorphism $C$ such that, simultaneously for $0\le m\le D$,
\[
 \dd^\sigma(G_{C_{[m]}})=(1+o_p(1)) L_\sigma(d,m)
\]
in both conventions, with an error uniform in $m$. Given any fixed $A>0$, one can also require
\begin{equation}\label{allcoords}
 \dd^\sigma(G_{C_I})=L_\sigma(d,|I|)+O_{p,A}(d/\lambda)
\end{equation}
for \emph{every} subset $I$ of size at most $A d\lambda$. A uniformly chosen isomorphism has these conclusions with probability tending to one, in the sense of uniform relative convergence in probability for the first conclusion.
\end{thm}

\begin{proof}
First choose an unrestricted uniform linear map $C:U\to\F^D$. Its probability of invertibility is
\[
 \prod_{i=1}^{D}(1-p^{-i})\ge c_p>0.
\]
Indeed the successive columns must avoid the spans of earlier columns, and the infinite product is positive by summability of $p^{-i}$. Conditional on invertibility the map is uniform among isomorphisms. It suffices to show that the required estimates fail on a set of unrestricted maps of probability tending to zero, with the deterministic dense-range estimate applied on invertibility.

For a fixed $I$, before conditioning, the map $C_I$ is uniform. We record the rates of decay from the proofs. Under $m=|I|\le A d\lambda$ every failure probability in Theorem~\ref{transition} is at most $p^{-c d^2}$ for some fixed $c>0$ and all sufficiently large $d$. In the spanning bound the exponent is
\[
 ds+m-D+\binom s2=-d^2/2+o(d^2).
\]
In the exceptional-frequency bound the negative term has order $d^{13/6}$. In the fiber and translation estimates the exponents are bounded above by negative constant multiples of $d^2$ by their displayed union bounds. The number of eligible subsets is at most
\[
 (1+\lfloor A d\lambda\rfloor)D^{\lfloor A d\lambda\rfloor}
       =p^{O_{p,A}(d(\log d)^2)}.
\]
This costs $p^{o(d^2)}$ and proves \eqref{allcoords}, by \eqref{countp} for the lower direction.

For the initial segments with $m\le D-d^{7/4}$, Proposition~\ref{middlerange} has failure probability at most $p^{-c' d^{7/4}}$ for some $c'>0$. The spanning test is the only estimate where we need this weaker exponent. There are at most $D+1$ initial segments. In the dense interval all conclusions for the initial segments follow on invertibility from Theorem~\ref{dense}.

To make the uniform relative claim precise, fix $\eps>0$. In \eqref{middle} let $C_p$ be a common bound for the implicit constant. Choose $A'$ greater than $A$, $p$ and $4C_p/\eps$. For $m>A'd\lambda$ the relative error in the upper estimate \eqref{middle} is at most
\[
 C_p/A'+ C_p\log\lambda/\lambda<\eps
\]
for large $d$. Apply the first part with $A'$ to the remaining sizes. The constant asserted in \eqref{allcoords} at sizes up to $A d\lambda$ can be kept from the separate application with $A$. The lower errors in \eqref{countp} tend uniformly to zero.

Finally condition on invertibility. Every failure probability just estimated increases by a factor at most $1/c_p$. This proves the convergence in probability. For deterministic choices, at each large $d$ minimize the maximum relative error on initial segments among isomorphisms satisfying \eqref{allcoords} with its stated constant. For every fixed $\eps>0$ this minimum is eventually at most $\eps$ by the probability statement. Hence it tends to zero.
\end{proof}

\subsection{A counting consequence}

Fix $m\le A d\lambda$. Linear surjections to $\F^m$ with the same kernel differ by an invertible linear map on the range. The resulting groups from the fixed triangular prescription are isomorphic, by that map on the central factor. Moreover every codimension-$m$ kernel occurs equally often. Consequently all but a fraction $p^{-\Omega_{p,A}(d^2)}$ of the codimension-$m$ subspaces of $U$ give quotients satisfying \eqref{fine} with a common error constant. Indeed the probability of surjectivity is bounded below by $c_p$ and the failure estimate before conditioning was $p^{-\Omega_{p,A}(d^2)}$.

This statement yields a lower bound on the number of isomorphism classes, too. A group isomorphism takes its commutator subgroup to its commutator subgroup and induces linear isomorphisms $P$ on the quotient and $Q$ on the derived group. The two maps $B_1,B_2$ therefore satisfy
\[
 Q B_1=B_2\big(\bigwedge\nolimits^2 P\big).
\]
Thus an isomorphism forces the kernels to be in the same $\GL(V)$ orbit. The reverse implication is unnecessary, which avoids any issue about the square map in characteristic two.

\begin{cor}\label{many}
For fixed $p,A$ and $1\le m\le A d\lambda$, the number of isomorphism classes in $\calG_p(d,m)$ satisfying both bounds \eqref{fine} with a common error constant is at least
\[
 (1-o_{p,A}(1))\,p^{m(D-m)-d^2}.
\]
\end{cor}
\begin{proof}
There are at least $p^{m(D-m)}$ subspaces of dimension $D-m$ in $U$, by taking graphs of linear maps from a fixed $(D-m)$-space to a fixed complementary $m$-space. The proportion statement applies to the whole Grassmannian. Each orbit contains at most $|\GL(V)|\le p^{d^2}$ subspaces.
\end{proof}

The estimate is useful particularly for $m$ of order $d\log d$. The subtraction of $d^2$ is then a lower-order correction in the exponent. In particular at the orders used for Theorem~\ref{main}, the construction supplies many nonisomorphic groups realizing the same asymptotic bound.

\section{Examples and the dependence on the group law}\label{examples}

\subsection{An abelian factor in the quotient}

We give a family for which the optimal diameter at the prescribed dimensions is smaller by a constant factor than the worst diameter of the displayed group. Fix $\gamma>0$, take
\[
 m=\lfloor\gamma d\lambda\rfloor,
 \qquad
 r=\min\{j:\tbinom j2\ge m\}.
\]
For large $d$, $r<d$. Choose any group $H\in\calG_p(r,m)$ and form
\[
 G=H\times\F^{d-r}.
\]
Then $G\in\calG_p(d,m)$. Choose a generating set consisting of basis lifts in $H$ and basis vectors in the second factor, each with the other component trivial. Projecting a word to its two factors separates it into two disjoint lists of letters. For this particular generating set the length of a pair is exactly the sum of the two lengths. It follows that
\begin{equation}\label{splitlb}
 \dd^\sigma(G)
 \ge b_\sigma(d-r)+\frac{r+m}{\log_p(c_\sigma r+1)}.
\end{equation}
Here we use the volume estimate on the chosen lifts of $H$.

Now $r\sim\sqrt{2m}$, so $r=o(d)$ and $\log_p r\sim\lambda/2$. Thus
\[
 \dd^\sigma(G)\ge(b_\sigma+2\gamma-o_p(1))d .
\]
In these same dimensions the optimal leading length from Theorem~\ref{profile} is $\max\{b_\sigma,\gamma\}d$. The gap arises because only the $r$ letters in the first factor can affect the commutator coordinates. Even the whole volume bound on $d$ letters misses this feature.

We can also bound the diameter from above for this example, allowing arbitrary mixtures of the two factors in the generating set. The argument indicates the effect of changing from the separated generating set.

\begin{prop}\label{split}
For the groups just constructed one has
\[
 \dd^\sigma(G)=(b_\sigma+2\gamma+o_p(1))d
\]
for each fixed $\gamma$.
\end{prop}
\begin{proof}
Select $d$ basis lifts from an arbitrary generating set of $G$. Among these lifts select $r$ whose projections to $H/[H,H]$ form a basis. Such a choice is possible since that projection has rank $r$. Denote their images in $H$ by $y_1,\ldots,y_r$. They generate $H$.

We must take care with the second component of these selected lifts. A word representing a prescribed element of $H$ need not lift to the element of $G$ with zero second component. However, the second component is determined by the image of the word in $H/[H,H]$. Indeed the second components of the $r$ lifts specify a linear map
\[
 T:H/[H,H]\longrightarrow\F^{d-r}
\]
on the basis given by the $y_i$. For every word in these letters with value $y$ in $H$, the second component equals $T(\bar y)$, where $\bar y$ is the abelianized value. This holds also for inverse letters.

Write the target in the $d$ quotient coordinates and first take a shortest coordinate word on the $d-r$ unselected letters to match their prescribed coordinates. Remove this prefix by left multiplication by its inverse in the group. The remaining target projects into the span of the selected $r$ basis elements. Thus its second component is $T$ of its abelianized first component, and any word writing the first component in the $y_i$ gives the exact remaining target. No inverse of the prefix needs to be appended to the constructed word.

The first cost is at most $b_\sigma(d-r)$. For the remaining cost use Theorem~\ref{dense} for $H$, since $m=\binom r2-O(r)$. It gives $(1+o_p(1))m/\log_p r$ even for positive letters. The result follows with \eqref{splitlb}.
\end{proof}

\subsection{A range of constants for the same dimensions}

Choose a real $\alpha$ with $1/2<\alpha<1$, take $r=\lfloor d^\alpha\rfloor$, and use the same $m=\lfloor\gamma d\lambda\rfloor$. For large $d$ we have $m\le\binom r2$. This time take $H\in\calG_p(r,m)$ realizing both upper bounds in Theorem~\ref{profile} at rank $r$. Then for $G=H\times\F^{d-r}$,
\[
 \dd^\sigma(G)=\left(b_\sigma+\frac{\gamma}{\alpha}+o(1)\right)d .
\]
In fact the separated generating set gives the lower bound as in \eqref{splitlb}, and the linear graph argument of Proposition~\ref{split} gives the upper bound $b_\sigma(d-r)+\dd^\sigma(H)$. The ratio $m/(r\log_p r)$ tends to infinity, so the second term has leading value $m/\log_p r$. Thus a continuum of limiting constants occurs without changing the sequence of pairs $(d,m)$.

\subsection{Directed versus undirected diameter}

At fixed prime and $m/(d\lambda)\to\gamma\ge0$, the common examples of Theorem~\ref{profile} satisfy
\[
 \frac{\dd^+(G)}{\dd(G)}
 \longrightarrow \frac{\max\{p-1,\gamma\}}
                       {\max\{\lfloor p/2\rfloor,\gamma\}} .
\]
For instance at $p=5$ this ratio equals two in the limit for $0\le\gamma\le2$, then decreases to one on $[2,4]$. With $p=2$ both quotient radii are $d$ and the leading directed and undirected diameters agree throughout. The actual generators in our binary examples may have order four. Thus equality of leading lengths does not rely on an assumption that every generating letter equals its inverse.

For $\gamma\ge p-1$ finite the same groups already have the optimal constant one in \eqref{liminf}. Indeed $m\sim\gamma d\lambda$, and
\[
 \frac{(m/\lambda)\log\log(p^{d+m})}{(d+m)\log p}
 =
 \frac{m}{d+m}\frac{\log((d+m)\log p)}{\log d}
 \longrightarrow1 .
\]
For $0<\gamma<b_\sigma$ the corresponding limit is $b_\sigma/\gamma$. At polynomially larger commutator dimensions, for example $m=\lfloor d^\beta\rfloor$ with $1<\beta<2$, the limit for the optimal examples is $\beta$. This follows from the same formula with $\log(d+m)/\log d\to\beta$. The free examples in \eqref{free} are at the upper end of this progression.

\section{A shorter route to the leading constant}\label{short}

For the constant in \eqref{liminf} alone, one may dispense with both the permutation schedule and the Fourier estimate. We give this variant to isolate the difference between the two asymptotic questions. It also replaces the triangular prescription by independent assignments of insertion positions, with no need to undo their effects on other data letters.

\begin{prop}\label{shortprop}
For every fixed prime $p$ there are groups in $\calG_p(d,m)$ with $m=\lceil d\lambda^5\rceil$ and
\[
 \dd^+(G)\le(1+o_p(1))m/\lambda .
\]
\end{prop}
\begin{proof}
Use $s=\lceil3\sqrt d\rceil$ reserved letters as before. Take $b$ as in \eqref{bchoice} and take
\[
 k=b\left\lceil\frac{\lceil m/d\rceil+1}{b}\right\rceil,
 \qquad n=d-s-k.
\]
Use the first $k$ letters as markers and the next $n$ as data letters. Partition the markers into $k/b$ successive blocks. For each block perform just the construction of Lemma~\ref{blocklem}, inserting each of the $n$ data letters once. Use all the data letters in every block and never insert any marker as a data letter.

Each marker and data pair occurs together in exactly one block, so the formal difference on that pair gives the assigned coordinate. Cross-block comparisons contribute nothing to differences. There are $p^{nk}$ distinct difference vectors, regardless of the entries on pairs of data letters. Moreover
\[
 nk=dk-(s+k)k\ge m,
\]
since $dk\ge m+d$ and $(s+k)k=O_p(\sqrt d\,\lambda^5+\lambda^{10})=o(d)$. The common word length satisfies
\[
 \frac{k}{b}(n+p^b)=(1+o_p(1))\frac m\lambda.
\]

For each basis use this one set of differences. Corollary~\ref{allimages} with $t=5d$ makes its image density at least $p^{-5d}$ simultaneously in all bases. Use Lemma~\ref{spanning} and Lemma~\ref{distance} with $a=3d$ to enlarge the image by corrections of size $O_p(\sqrt{md})$ using unreserved images. Lemma~\ref{finalcover} adds one further term. As before the Hamming coordinates are chosen only from unreserved images, and the coverage implication is imposed before intersecting the high-probability events. This supplies one map with all the required properties.

Choose the suffix for the quotient at cost at most $(p-1)d$. The cost of all corrections and the suffix is
\[
 O_p(\sqrt{md}+d)=O_p(d\lambda^{5/2})=o_p(m/\lambda).
\]
Proposition~\ref{translate} finishes the proof.
\end{proof}

For these groups $\log(d+m)\sim\log d$, so the proposition and Corollary~\ref{lowerglobal} suffice for \eqref{liminf}. However
\[
 \log_p(d+m)=\lambda+5\log_p\lambda+o(1).
\]
Even an ideal length $(d+m)/\lambda$ on this sequence would leave a loss of about $4\log_p\lambda$ in the denominator relative to \eqref{order}. This loss comes from the number of available letters. It cannot be removed just by sharpening the estimate on the Hamming radius.

\section{Further questions}

Two natural problems remain after the determination of the leading constant. First, for fixed $p$ and either convention one can ask whether the bounded remainder
\[
 \frac{N}{M_p^\sigma(N)}-\log_p N+\log_p\log_p N,
 \qquad M_p^-=M_p,
\]
has a limit. The volume bound and the construction leave room at this scale. The factorial loss in Lemma~\ref{perm} and the cost of passing from high density to full coverage both enter the bounded term. Even the choice of the optimal ratio between $d$ and $N/\log_p N$ can matter there.

Second, the maximum of $\dd(G)$ at prescribed $d,m$ is much less constrained by the present results. Bayasgalan \cite[Corollaries 4.1 and 4.2]{Bay} gives a uniform upper bound for groups of Frattini class at most two. The deterministic construction here sharpens the leading length in the dense range. At intermediate dimensions, Proposition~\ref{split} shows that projecting a count of words from all $d$ generators directly onto the commutator subgroup can give an incorrect prediction for a particular group. A uniform estimate in this range would have to allow the commutators to be concentrated on relatively few quotient directions.

The probabilistic proofs give existence and a distribution on maps. They do not give an efficient procedure for testing a sampled map against every generating set or finding the promised words for an arbitrary target. The full triangular construction is different in this respect. With the pair images given explicitly, solving a linear system gives a preimage of a desired central element. The successive choices in Proposition~\ref{tri} then write a word. Finding a comparably direct construction with the sharp length at the transition is a separate problem.

\end{document}